\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Which tokens survive top-p sampling under logit uncertainty?}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\title[Top-$p$ sampling under logit uncertainty]{Which tokens survive top-$p$ sampling under logit uncertainty?}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\subjclass[2020]{Primary 68T07, 90C25; Secondary 68W40}
\keywords{nucleus sampling, top-p sampling, top-k truncation, logit uncertainty, support recovery, robust decoding}
\hypersetup{pdfkeywords={nucleus sampling, top-p sampling, top-k truncation, logit uncertainty, support recovery, robust decoding}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
For each proposed vocabulary we determine every probability
threshold at which it can be the output of nucleus sampling under
interval uncertainty in the logits. The thresholds form one interval
and the test constructs a realizing vector in sorting time.
We also compute all possible and compulsory tokens simultaneously,
including when a top-$k$ filter precedes renormalization. The smallest
and largest attainable nucleus sizes without a preliminary filter
have explicit formulas and witnesses. Each computation takes
$O(n\log n)$ time and linear space with fixed tie priorities.
\end{abstract}
\maketitle

\section{Membership with fixed tie priority}

Nucleus sampling \cite{holtzman} keeps the shortest decreasing prefix
of probabilities with mass at least $p$, where $0<p<1$. Suppose the
unnormalized weights vary independently in the box
\[
             0<l_i\le w_i\le u_i,\qquad 1\le i\le n .
\]
Exponentiate logit endpoints after division by a positive temperature
to obtain this model. Normalize by $W=\sum_i w_i$ and break ties in
favour of the smaller index. Write $N_p(w)$ for the retained set.
Separate coordinate bounds on softmax \cite{wei} do not describe
which tokens precede a specified token under the same perturbation.
Conformal nucleus sampling \cite{conformal} calibrates a threshold
using labelled observations. Here we fix the weight intervals and
determine which outcomes they permit.

Define the sets of possible and forced predecessors of $i$ by
\begin{align*}
 E_i&=\{j\ne i:u_j>l_i\ \text{or}\ (u_j=l_i,\ j<i)\},\\
 F_i&=\{j\ne i:l_j>u_i\ \text{or}\ (l_j=u_i,\ j<i)\}.
\end{align*}
Using $u(E)=\sum_{j\in E}u_j$ and similarly for $l$, put
\[
 b_i=\frac{u(E_i)}{u(E_i)+l(E_i^c)},\qquad
 a_i=\frac{l(F_i)}{l(F_i)+\sum_{j\notin F_i}\min(u_j,u_i)}.
\]

\begin{theorem}\label{thm:membership}
Token $i$ belongs to every nucleus if and only if $b_i<p$, and to
some nucleus if and only if $a_i<p$. All the thresholds are computable
together in $O(n\log n)$ time and $O(n)$ space.
\end{theorem}
\begin{proof}
Membership means that the mass strictly preceding $i$ is less than
$p$. Its maximum is $b_i$, since all predecessors lie in $E_i$ and
setting the weights in $E_i$ to upper endpoints and the complement to
lower endpoints puts precisely $E_i$ first relative to $i$.

Raising $w_i$ to $u_i$ can only reduce preceding mass. Then every
member of $F_i$ precedes $i$ and contributes at least its lower weight.
Every nonpredecessor, including $i$, contributes at most
$\min(u_j,u_i)$. This gives the lower bound $a_i$. Set forced
predecessors to their lower weights and other weights to the indicated
caps. When $j<i$ and the cap equals $u_i$ for a nonforced $j$,
approach it from below, possible since $l_j<u_i$. This proves the
infimum formula. The strict membership test works also when the
infimum is unattained.

Sort once by each endpoint, resolving ties by index. The sets $E_i$
and $F_i$ are initial segments in the respective descending lists
cut at the comparison with $i$, excluding $i$ itself. Prefix sums and
binary search give their sizes and endpoint sums. The capped sum over
all indices follows from a search in the upper list. Subtract
$|F_i|u_i$ to remove the forced predecessors. This proves the cost.
\end{proof}

\begin{corollary}\label{cor:cap}
If the nucleus is subsequently cut to its first $h$ tokens, add
$|E_i|<h$ to the universal test and $|F_i|<h$ to the existential
test. Both implications are reversible.
\end{corollary}
\begin{proof}
The two constructions above attain the extremal predecessor counts
at the same time as the corresponding masses or their limits.
\end{proof}

\section{How many tokens can be retained?}

Membership tests taken separately need not give attainable counts.
Write $L=\sum_i l_i$, and arrange
$c_i=(1-p)u_i+p l_i$ in decreasing order $c_{(1)}\ge\cdots\ge c_{(n)}$.
For $t>0$ put
\[
 w_i(t)=\min(u_i,\max(l_i,t)),\qquad
 H(t)=\frac{p\sum_i w_i(t)-\sum_i(l_i-t)_+}{t}.
\]
Here $s_+=\max(0,s)$ and $\mathcal T$ is the set of all endpoints.
\begin{theorem}\label{thm:size}
The minimum and maximum of $|N_p(w)|$ are respectively
\[
  K_-=\min\left\{k:\sum_{j=1}^k c_{(j)}\ge pL\right\},\qquad
  K_+=\left\lceil\max_{t\in\mathcal T}H(t)\right\rceil.
\]
The lower extreme is attained by setting the first $K_-$ weights in
the $c$ order to their upper endpoints and the rest to their lower
endpoints. The upper extreme is attained by $w(t)$ at any maximizing
endpoint. Both computations take $O(n\log n)$ time and linear space.
\end{theorem}
\begin{proof}
Let $S_k$ denote the sum of the $k$ largest weights. The nucleus has
size at most $k$ if and only if $S_k-pW\ge0$. For any set $J$ of
size $k$, the maximum of $\sum_{i\in J}w_i-pW$ is
$\sum_{i\in J}c_i-pL$ by endpoint selection. Maximizing over $J$
proves the first formula.

For the second, the sum of the largest $k$ entries satisfies the
standard threshold identity \cite{ot}
\[
 S_k(w)=\min_{t\ge0}\left\{kt+\sum_i(w_i-t)_+\right\}.
\]
Indeed the expression majorizes every $k$-term sum, with equality at
the $k$th largest weight for $k\ge1$, or at $\max_i w_i$ for $k=0$.
For fixed $t$ the summand $(w_i-t)_+-p w_i$ decreases up to $t$
and then increases. Minimize first over the weights, choosing $w_i(t)$.
Thus some weight vector has $S_k-pW<0$ precisely when $k<H(t)$
for some $t>0$, since at zero the expression is positive. Between
successive endpoints $H$ is a constant plus a multiple of $1/t$.
It increases below the first endpoint and decreases above the last.
Consequently the largest attainable size is the asserted ceiling.
At a maximizing endpoint the clipped vector witnesses the strict
inequality for $k=K_+-1$.

For the cost, sort the two endpoint lists and store partial sums.
At any level the terms with $l_i>t$ and $u_i<t$ contribute their
respective endpoint sums, and every other clipped weight equals $t$.
Binary searches therefore suffice at all $2n$ endpoints.
\end{proof}

\begin{example}\label{ex:nucleus}
Take intervals $[6,9],[2,5],[2,5],[1,1]$ and $p=13/20$.
Only token one is compulsory. Token four is impossible and either
middle token can be selected. The largest possible single probability
is $9/14<13/20$, while $(9,5,2,1)$ reaches the threshold with two
tokens. At level five the clipped vector is $(6,5,5,1)$. Its top two
carry $11/17<13/20$, so three are necessary there. Thus the attainable
size range is two through three despite a single compulsory token.
\end{example}

For a fixed box the membership thresholds are independent of $p$.
In particular the entire set is invariant precisely for
$p\in(0,1)\setminus\bigcup_i(a_i,b_i]$. Sorting interval endpoints
once reports all such threshold ranges.

\section{Which sets can occur together?}

Tokenwise possibility does not decide whether an entire proposed
vocabulary can occur. We allow a top-$k$ filter \emph{before}
nucleus sampling. Sort all weights, retain the first $k$, renormalize
on these $k$ and take the shortest prefix reaching $p$. Denote the
result by $N_{p,k}$, so $N_{p,n}=N_p$. Write $S_h$ for the sum of
the largest $h$ entries of a list, with $S_0=0$.

Fix a proposed set $J$ of size $1\le r\le k$. First check that
putting all $J$ at upper endpoints and its complement at lower
endpoints puts $J$ first, with the given tie order. If this fails,
$J$ is impossible. Otherwise put
\[
 t_0=\max\{\min_{i\in J}l_i,\max_{i\notin J}l_i\},\qquad
 t_1=\min_{i\in J}u_i,\qquad H(t)=\sum_{i\in J}\max(l_i,t),
\]
using zero for an empty outside maximum. In this section $H$ refers
to the inside sum. For $h=k-r$ set
\[
 Z(t)=S_h\big((\min(u_i,t))_{i\notin J}\big),\quad
 Z_0=S_h((l_i)_{i\notin J}),\qquad U=\sum_{i\in J}u_i .
\]

\begin{theorem}\label{thm:joint}
After the order check, the thresholds for which $J$ can occur as
$N_{p,k}$ form the single interval
\[
 (p_-,p_+]\cap(0,1),\qquad
 p_-=\min_{t_0\le t\le t_1}\frac{H(t)-t}{H(t)+Z(t)},\qquad
 p_+=\frac{U}{U+Z_0}.
\]
Both endpoints and a realizing weight vector for any admitted $p$
can be computed in $O(n\log n)$ time and linear space.
\end{theorem}
\begin{proof}
Increasing inside weights and decreasing outside weights preserve
the order check, proving its necessity. At any vector with $J$ first
write $t=\min_{i\in J}w_i$, $Y=\sum_{i\in J} w_i$, and $Z$ for the
largest $h$ outside weights summed. The admitted thresholds are
\[
              \frac{Y-t}{Y+Z}<p\le\frac{Y}{Y+Z}.
\]
The upper endpoint is maximized by the order-check vector. For the
lower endpoint $t_0\le t\le t_1$, $Y\ge H(t)$, $Z\le Z(t)$,
giving the asserted lower bound by monotonicity.

For any such $t$, take inside weights $\max(l_i,t)$ and outside
weights $\min(u_i,t)$. Their order may have ties across the boundary,
but every positive convex combination towards the order-check vector
satisfies the required tie priorities. Indeed each required weak
comparison holds at both endpoints and every required strict one
holds at the order-check vector. Thus the lower bound is an infimum.
Only endpoints of the range and breakpoints of $H,Z$ need be tested,
since the quotient is fractional linear between them. The largest
$h$ upper endpoints outside $J$ stay largest upon clipping. Sorting
and sweeping now gives the claimed complexity.

Use a minimizing clipped vector and move towards the order-check
vector on the segment just described. The sum of the largest $h$
outside coordinates could change its active set along the segment.
For a linear-time interpolation after sorting, first lower all outside
coordinates to their lower endpoints and then raise all inside
coordinates to their upper endpoints. To impose strict priorities
at the start, first move the clipped vector by a sufficiently small
positive fraction towards the order-check vector. This fraction can
be found without sorting along the segment. In the inequality
$Y-t-p(Y+Z)<0$ at the clipped vector the slack is positive.
The change at fraction $\alpha$ is at most
$3\alpha\sum_i u_i$, by the Lipschitz bounds for a minimum and a
sum of largest coordinates. Choose $\alpha$ so this cost is below
the slack.

If the upper endpoint is already at least $p$, stop. Otherwise
decrease the outside weights by a common cap, respecting lower
bounds, until the upper endpoint reaches $p$ or all are at their
lower bounds. Along this path the outside weights are
$\max(l_i,\min(w_i,c))$ at cap $c$. Their largest $h$ sum is
piecewise affine with knots at the outside $l_i,w_i$. Between knots
the entries above $c$ are fixed lower bounds, those below $c$ are
fixed starting weights and the rest equal $c$. Sorted endpoint sums
give the largest $h$ sum on each piece by taking these three groups
in order. Scan to the first crossing. If none occurs, increase
inside weights linearly to their upper bounds. There is now a crossing
because $p\le p_+$. At equality the last inside weight is positive,
so the lower inequality is strict. This proves realization and the
stated time bound.
\end{proof}

\section{Membership after preliminary truncation}

For a single token there is no need to enumerate sets containing it.
Let $f_i=|F_i|$, $e_i=|E_i|$. When $f_i<k$ put
\[
 a_{i,k}=\frac{l(F_i)}
 {l(F_i)+S_k((\min(u_j,u_i))_{j=1}^n)-f_i u_i}.
\]
When $e_i<k$ put
\[
 b_{i,k}=\frac{u(E_i)}{u(E_i)+l_i+
        S_{k-e_i-1}((l_j)_{j\notin E_i\cup\{i\}})} .
\]

\begin{theorem}\label{thm:prefilter}
Token $i$ occurs for some feasible vector if and only if
$f_i<k$ and $a_{i,k}<p$. It occurs for every vector if and only if
$e_i<k$ and $b_{i,k}<p$. At fixed $k$ all tests together take
$O(n\log n)$ time and linear space.
\end{theorem}
\begin{proof}
When $i$ survives the preliminary filter, at least the members of
$F_i$ precede it and all nonpredecessors weigh at most $u_i$.
The largest possible sum of the remaining $k-f_i$ slots is bounded
by the top-$k$ capped sum minus $f_i u_i$ because the forced
indices have cap $u_i$. Any extra predecessors only decrease the
available slots. The lower-ratio construction in
Theorem~\ref{thm:membership} attains this infimum or approaches it.
If $f_i\ge k$ the preliminary filter always excludes $i$.

If $e_i\ge k$ all possible predecessors can precede $i$ together,
excluding it. Otherwise every retained prefix of length $k$
contains $i$. The preceding weights sum to at most $u(E_i)$.
Among the retained nonpredecessors there are $i$ and at least
$k-e_i-1$ members outside $E_i\cup\{i\}$, with sum at least that
of the indicated largest lower bounds and $l_i$. The upper-ratio
construction of Theorem~\ref{thm:membership} attains the resulting
bound.

Evaluate the capped sums by prefix sums of sorted upper endpoints.
For the outside sums sweep tokens $i$ in decreasing order of $l_i$,
breaking ties by index. Maintain all $j$ with $(u_j,-j)$ strictly
below $(l_i,-i)$ in lexicographic order, initially inserting the
eligible entries and removing those passed in the sweep. These
are precisely the outside indices. A balanced tree on lower
endpoints with subtree counts and sums returns any largest partial
sum in logarithmic time. Each index is inserted and removed at
most once.
\end{proof}

\section*{Nuclei along a shared logit perturbation}
In Theorem~\ref{thm:joint} the logits can move independently.
Suppose instead that $w_i(t)=\exp(a_i+b_it)$ for $0\le t\le1$.
For odd $n$ at $p=1/2$, scaling all logits sufficiently close to
zero preserves their order and keeps the boundary at rank
$(n+1)/2$. This links enumeration of nuclei to the middle level
of a line arrangement and the planar $k$-set problem
(Dey, \emph{Improved bounds for planar $k$-sets and related
problems}, 1998, and T\'oth, \emph{Point sets with many $k$-sets},
2001). With unrestricted spread the boundary itself changes rank.

\begin{slateconjecture}
For each fixed $0<p<1$ and every $\varepsilon>0$,
\[
 \sup_{a,b\in\mathbb R^n}
 \#\{N_p(w(t)):0\le t\le1\}
       = O_{p,\varepsilon}(n^{1+\varepsilon}).
\]
\end{slateconjecture}

\begin{slatequestion}
For $w_i(z)=\exp(a_i+\langle b_i,z\rangle)$ on $[0,1]^2$,
how many connected components can the realization region
$\{z:N_{1/2}(w(z))=J\}$ of one prescribed set have, in the
worst case over $J$ and the coefficients? Is the growth polynomial
in $n$ even though the two mass tests inside the ranking region
involve signed sums of exponentials?
\end{slatequestion}

\begin{slatequestion}
Along the one-parameter path, take independent standard Gumbel
intercepts and independent uniform slopes on $[-1,1]$, all mutually
independent. What normalization and limiting law govern the number
of changes of $N_p$ on $[0,1]$, counting returns? The tails of
$e^{a_i}$ have index one, so extreme tokens and the movement of the
mass boundary must be tracked together.
\end{slatequestion}

\end{document}